\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{booktabs,tabularx,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue,
    bookmarksnumbered=true,
    pdfdisplaydoctitle=true
]{hyperref}
\usepackage{enumitem}
\usepackage{longtable}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Vol}{\operatorname{Vol}_4}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Ufour}{U_4^{(1)}}
\newcommand{\KU}{K_U}
\newcommand{\RM}{K_{\mathrm{RM}}}
\newcommand{\Bfive}{\mathcal B_5}
\newcommand{\PAMO}{P_{\mathrm{AMO}}^{(1)}}
\newcommand{\Mfour}{M_4^{(1)}}
\newcommand{\Tsep}{\frac{4437}{20000}}

\title[Volume comparison for constant-width bodies]{Volume Computation and Comparison for
Four-Dimensional Bodies of Constant Width}
\author{Hangang Wang}
\date{October 27, 2026. Revised preprint.}
\thanks{\textbf{Affiliations.} China University of Geosciences (Wuhan),
China (home institution); University of Manitoba, Canada (visiting research
institution; Mitacs Globalink Research Intern, 2026).}
\thanks{\textbf{Acknowledgements.} Most of this work was completed during
the author's 2026 Mitacs Globalink Research Internship at the University
of Manitoba. The author gratefully acknowledges Mitacs for its support
and thanks Professor Andriy Prymak for supervising the project and for
his generous guidance in developing more effective research and learning
methods.}
\thanks{\textbf{AI assistance and manuscript preparation.} The research
was conducted by the author under the supervision of Professor Andriy
Prymak. The initial manuscript was primarily written by the author. AI
tools subsequently assisted with the organization, revision, and editorial
refinement of the final manuscript, as well as selected mathematical
arguments, auxiliary checks, and code development. OpenAI's \emph{GPT-5.6
Sol, GPT-6 Sol, and Astra} were used for mathematical and computational
assistance, while Claude provided limited editorial assistance with the
\LaTeX{} manuscript. Codex assisted with final \LaTeX{} editing and
source-file packaging. The author takes responsibility for the mathematical
content and conclusions.}
\thanks{\textbf{Human review and verification.} The author has reviewed,
checked, and understood all parts of the manuscript, including the
mathematical arguments, computational methods, and the validation logic
supporting the certified numerical results. The scope of computational
certificate checking and reproduction is documented in
Appendix~\ref{app:repro} and the accompanying repository. This statement
does not imply that every full-scale production computation was
independently rerun, nor does it claim formal verification or independent
peer review.}

\hypersetup{pdftitle={Volume Computation and Comparison for Four-Dimensional Bodies of Constant Width},pdfauthor={Hangang Wang}}
\begin{document}

\begin{abstract}
We compute and compare the volumes of explicit four-dimensional bodies
of constant width one. The original five-entry comparison consists of
the simplex-symmetric projection body $U_4$, the canonical raised
Meissner pair, the canonical raise of $U_3$, the body $\mathcal B_5$, and $M_4$.
We combine exact geometric formulas, numerical integration, interval
enclosures and inscribed rational polytopes to obtain a certified strict
ordering of their volumes. We also compare $U_4$ with the direct
four-dimensional AMO peabody. The two raised Meissner bodies are proved
noncongruent but exactly equal in volume. An introductory account explains
why different constructions benefit from different computational methods,
and distinguishes approximate volume estimates from inequalities certified
by exact or outward-rounded arithmetic.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}
A body has constant width one if the distance between its two parallel
supporting hyperplanes is one in every direction. The Blaschke--Lebesgue
problem asks how small its volume can be. This note concerns a finite
comparison in dimension four: which of several explicit constructions has
the smallest volume? It does not assert a global minimizer among all
four-dimensional bodies of constant width.

In dimension three, the minimum-volume problem remains open
\cite[Section~14.2]{MMO}. The two classical, noncongruent Meissner bodies
have the same width-one volume, approximately $0.419860046$, and are
conjectured to minimize volume; see \cite[Section~8.3.3]{MMO} and
\cite{KW}. The tetrahedrally symmetric body $U_3$ has slightly larger
volume \cite{ABPR}. A recent preprint proves the universal lower bound
$1651/4000=0.41275$ for width-one bodies \cite[Theorem~1.1]{Jiang2026};
this still leaves a gap to the Meissner volume.

The five entries in the original comparison are the projection body
$\Ufour$ \cite{ABPR}, the canonical raises of the two Meissner bodies
\cite{KW,LRO} (counted as one volume class), the canonical raise $\KU$
of $U_3^{(1)}$ \cite{ABPR,LRO}, the body $\Bfive$ \cite{MRP}, and
$\Mfour$ \cite{ABNPR}. The direct four-dimensional peabody $\PAMO$
\cite{AMO4} is included as an additional comparison. The two raised
Meissner representatives are different bodies: we prove that they are
noncongruent and nevertheless have exactly the same volume. All volumes
below use width one; changing width by a factor $w$ changes
four-dimensional volume by $w^4$. Four-dimensional volume is denoted by $\Vol$;
the superscripts $(1)$ and $(2)$ specify the width of a scaled body.
The symbols $K_F,K_V$ denote the two raised Meissner bodies, and
we fix $\RM:=K_F$. Equality of its volume with that of $K_V$ is part of the results below.

\subsection{Main results}
We use the rational separator
\begin{equation}\label{eq:T}
 T=\Tsep=0.22185.
\end{equation}
\begin{theorem}[Certified comparison]\label{thm:main-separator}
For the width-one constructions defined in Section~\ref{sec:prelim},
\begin{equation}\label{eq:five-chain}
 \Vol(\Ufour)<\Vol(\RM)<\Vol(\KU)<\Vol(\Bfive)<\Vol(\Mfour),
\end{equation}
where $\Vol(\RM)=\Vol(K_F)=\Vol(K_V)$. Moreover,
\begin{equation}\label{eq:main-separator}
 \Vol(\Ufour)<T<\Vol(K)
 \quad\text{for }K\in\{K_F,K_V,\KU,\Bfive,\PAMO,\Mfour\}.
\end{equation}
\end{theorem}

\begin{theorem}[Geometry of the raised pair]\label{thm:RM-pair-intro}
The canonical four-dimensional raises of the two classical Meissner bodies
satisfy $K_F\not\cong K_V$ and $\Vol(K_F)=\Vol(K_V)$.
\end{theorem}

The first theorem follows by separating validated intervals; its proof is
collected in Section~\ref{sec:main-proof}. Equality in the second theorem
is geometric: a decomposition of horizontal slices gives equality above
the original hyperplane, and a decomposition of forbidden regions gives
equality below it. Noncongruence is a finite rigidity argument.

\subsection{How the volumes are computed and compared}
\paragraph{Averaging radial lengths.}
Looking from an interior point, let $\rho(u)$ be the distance to the
boundary in direction $u\in S^3$. Then
\[
 \Vol(K)=\frac14\int_{S^3}\rho(u)^4\,d\sigma(u)
 =\frac{\pi^2}{2}\,\mathbb E[\rho(U)^4],
\]
where $U$ is uniform on $S^3$. This suggests sampling directions.
Independently scrambled Sobol samples were used for exploration; their
variation measures numerical stability, whereas a deterministic enclosure
requires the additional checks below.

\paragraph{Using symmetry before integrating.}
For $\Ufour$, an explicit support function and curvature identities
reduce the spherical integral to one one-dimensional and two
two-dimensional integrals. The reduction in Section~\ref{sec:U4} is
exact; directed interval arithmetic encloses their values.

\paragraph{Filling from inside.}
Certified interior points form a polytope whose volume is a lower bound.
Determinants give its simplex volumes. Membership and nonoverlap require
proof: a prescribed fan supplies nonoverlap, while the more efficient
raised-Meissner construction uses an exact convexity audit.

\paragraph{Bounding from outside.}
Keeping finitely many of the defining unit balls enlarges their
intersection, giving an upper radial bound. Outward-rounded quadrature
with a proved remainder bounds its integral. Body~5 instead uses a
boundary integral, and $M_4$ has a closed formula.

\paragraph{Matching the method to the body.}
An upper bound for one body below a lower bound for another proves the
comparison. These constructions need different computational methods;
forcing all of them into the same discretization would add work without
strengthening that argument.

\subsection{Numerical scale and certificate status}
The sharpened $U_4$ certificate, reproduced by a new production run, gives
\begin{equation}\label{eq:U4-current}
 0.2218357659033942<\Vol(\Ufour)<0.2218363538061581<T.
\end{equation}
This enclosure implies rounding to $0.221836$ to six decimal places.
The terminal certificate, completed checkpoint and production log are
included in the supplement (Appendix~\ref{app:repro}). The weaker enclosure
\eqref{eq:U4-bound} already suffices for the strict comparisons below.
Table~\ref{tab:summary} uses deliberately outward-coarsened endpoints
for the other bodies. Their wider intervals do not determine six decimal
places, but they suffice for every asserted comparison.

\begin{table}[htbp]
\centering\small
\caption{Volume information for width-one bodies. Each interval is a
deterministic enclosure from the recorded certificate, not a confidence
interval. The AMO row gives a lower bound only.}
\label{tab:summary}
\begin{tabularx}{\textwidth}{@{}l l X@{}}
\toprule
Body & Certified enclosure or bound & Method \\
\midrule
$\Ufour$ & $(0.2218357659,\ 0.2218363539)$ & Reduced integral, Arb \\
$K_F,K_V$ & $(0.2218691661,\ 0.2225951796)$ & Inner polytope; outer balls \\
$\KU$ & $(0.2226282500,\ 0.2228681169)$ & Inner simplices; outer balls \\
$\Bfive$ & $(0.2228776464,\ 0.2229911765)$ & Boundary-piece integration \\
$\Mfour$ & $0.2480396734\ldots$ & Exact closed form \\
\midrule
$\PAMO$ (additional) & $>0.2220978270$ & Certified inner fan \\
\bottomrule
\end{tabularx}
\end{table}

The approximate AMO volume is $0.2244750148$, suggesting a position between
Body~5 and $M_4$. We do not use that approximate placement in the certified
chain. Nor does being the smallest in this finite list imply that $U_4$
minimizes volume among all constant-width bodies: its volume-decreasing
deformations are the subject of a separate manuscript.

\paragraph{Guide to the paper.}
Section~\ref{sec:prelim} specifies the constructions.
Sections~\ref{sec:U4} and~\ref{sec:RM} explain the $U_4$ integral and the
raised Meissner pair. Section~\ref{sec:certificates} describes the
certified endpoints and Section~\ref{sec:main-proof} assembles them.
The appendices contain the angular calculations, the optional common-fan
construction, membership certificates, and reproducibility information.

\section{Preliminaries and the candidate bodies}\label{sec:prelim}
\subsection{Support functions and constant width}
We use the Euclidean norm and inner product. The vectors $e_i$ are the
standard coordinate vectors, and $\one_j=(1,\ldots,1)\in\R^j$.
For a linear subspace $E$, write $S(E)=\{u\in E:\|u\|=1\}$ and let
$P_E$ be orthogonal projection onto $E$. Surface measure $\sigma_d$ on
a unit $d$-sphere is unnormalized; in particular, $\sigma_0$ is counting
measure and $\sigma_3(S^3)=2\pi^2$. We omit the subscript when the sphere
is clear. The notation $\overline B_d(a,r)$ means the closed Euclidean
ball in $\R^d$; its dimension may also be omitted.

Let $K\subset\R^n$ be a convex body. Its support function is
\[
 h_K(u)=\max_{x\in K}\langle x,u\rangle,
 \qquad u\in S^{n-1}.
\]
The width in direction $u$ is $h_K(u)+h_K(-u)$.  Hence $K$ has constant width $w$ if
\begin{equation}\label{eq:cw}
 h_K(u)+h_K(-u)=w
\end{equation}
for every $u\in S^{n-1}$. Reported volumes use width one; the auxiliary
width-two formulas below are explicitly marked.

A width-$w$ body is the intersection of all radius-$w$ balls centered at its points,
\begin{equation}\label{eq:ball-intersection}
 K=\bigcap_{a\in K}\overline B(a,w);
\end{equation}
see \cite[Theorem~6.1.4]{MMO}.  This description is repeatedly used in the endpoint certificates below.

\subsection{Canonical dimension raising}
Let $H\subset\R^n$ be an affine hyperplane and let $K_0\subset H$ be a width-one body in $H$. Choose the two closed half-spaces $H_+,H_-$ bounded by $H$; when $H=\R^{n-1}\times\{0\}$, these mean $x_n\ge0$ and $x_n\le0$, respectively. For the canonical choice of the auxiliary set in the construction of Lachand--Robert and Oudet \cite[Theorem~4.1]{LRO}, define
\begin{align}
 K_+(K_0)&=H_+\cap\bigcap_{q\in K_0}\overline B(q,1),\label{eq:Kplus}\\
 K_-(K_0)&=H_-\cap\bigcap_{x\in K_+(K_0)}\overline B(x,1),\label{eq:Kminus}
\end{align}
and
\begin{equation}\label{eq:raise}
 \mathcal R(K_0)=K_+(K_0)\cup K_-(K_0).
\end{equation}
Then $\mathcal R(K_0)$ has constant width one and
\begin{equation}\label{eq:section}
 \mathcal R(K_0)\cap H=K_0.
\end{equation}
If $H=\R^{n-1}\times\{0\}$, the positive half has the graph description
\begin{equation}\label{eq:height}
 K_+(K_0)=\{(y,s):y\in K_0,\ 0\le s\le(1-F_{K_0}(y)^2)^{1/2}\},
 \qquad
 F_{K_0}(y)=\max_{q\in K_0}\|y-q\|.
\end{equation}

\subsection{The simplex-symmetric bodies \texorpdfstring{$M_n$}{Mn} and \texorpdfstring{$U_n$}{Un}}
For $x\in\R^n$, set $(x_+)_i=\max\{x_i,0\}$ and
$(x_-)_i=\max\{-x_i,0\}$, so both parts have nonnegative coordinates
and $x=x_+-x_-$. The width-two body of \cite{ABNPR} is
\begin{equation}\label{eq:Mn}
 M_n^{(2)}=
 \left\{x:\ \|x_+\|^2+(\|x_-\|+\sqrt2)^2\le4\right\}.
\end{equation}
Let $H_n=\one_{n+1}^\perp\subset\R^{n+1}$ and let $P_n$ be the orthogonal projection onto $H_n$.  The body
\begin{equation}\label{eq:Un}
 U_n^{(2)}=P_n(M_{n+1}^{(2)})
\end{equation}
has constant width two and the full symmetry group of a regular $n$-simplex \cite{ABPR}.  We write
\[
 U_n^{(1)}=\frac12U_n^{(2)},
 \qquad
 M_n^{(1)}=\frac12M_n^{(2)}.
\]

The other comparison bodies are denoted by
\[
 \KU=\mathcal R(U_3^{(1)}),
 \qquad
 \Bfive,
 \qquad
 \PAMO,
 \qquad
 \Mfour.
\]
Here $\Bfive$ is the width-one normalization of the body constructed in \cite{MRP}, and $\PAMO$ is the width-one normalization of the direct four-dimensional focal-quadric peabody of \cite{AMO4}.

\section{The volume of \texorpdfstring{$U_4$}{U4}}\label{sec:U4}
We record the analytic reduction used for the $U_4$ upper bound in Theorem~\ref{thm:main-separator}.  Work first in width two.  Let
\[
 H_4=\left\{u\in\mathbb R^5:\sum_{i=1}^5u_i=0\right\},
 \qquad S(H_4)=H_4\cap S^4.
\]
For $u\in S(H_4)$ set
\[
 r(u)=\|u_+\|,
 \qquad s(u)=\|u_-\|,
 \qquad m(u)=\sum_{u_i>0}u_i.
\]
Since $\|u\|=1$, one has $r^2+s^2=1$.  The support function of the width-two projection body is
\begin{equation}\label{eq:U4-support}
 H(u)=
 \begin{cases}
 \sqrt2\,r(u),&r(u)\ge s(u),\\[0.2em]
 2-\sqrt2\,s(u),&r(u)\le s(u).
 \end{cases}
\end{equation}
Let
\[
 D=\{u\in S(H_4):r(u)\ge s(u)\}.
\]
On a sign cell in $D$ with $k$ positive coordinates, put
\[
 Q_H=\nabla^2_{S^3}(\sqrt2 r)+\sqrt2 r I.
\]
Here $S(H_4)$ is identified isometrically with $S^3$; $\nabla^2_{S^3}$
is the spherical Hessian and $I$ is the identity on the tangent space.

\begin{proposition}[Curvature-radius spectrum]\label{prop:U4-spectrum}
For $k\ge2$, the eigenvalues of $Q_H$ on the tangent space are
\[
 \underbrace{\alpha,\ldots,\alpha}_{k-2},\quad \beta_k,
 \quad\underbrace{0,\ldots,0}_{4-k},
\]
where
\begin{equation}\label{eq:alpha-beta}
 \alpha=\frac{\sqrt2}{r},
 \qquad
 \beta_k=\frac{\sqrt2\bigl((5-k)r^2+m^2\bigr)}{5r^3}.
\end{equation}
For $k=1$, $Q_H=0$.
\end{proposition}

\begin{proof}
Let $P$ be the positive coordinate set and let $A_P:H_4\to H_4$ be coordinate projection onto $P$ followed by orthogonal projection to $H_4$.  The homogeneous first-branch support function is $F_P(x)=\sqrt2\langle A_Px,x\rangle^{1/2}$.  Its Euclidean Hessian restricted to the tangent space is
\[
 \frac{\sqrt2}{r}\left(A_P-\frac{A_Pu\otimes A_Pu}{r^2}\right).
\]
The spectrum of $A_P$ on $H_4$ is
\[
 1^{[k-1]},\qquad \frac{5-k}{5},\qquad 0^{[4-k]}.
\]
The zero-sum directions supported on $P$ and orthogonal to $u$ give $k-2$ copies of $\alpha$, while the projections of $\ker A_P$ onto $u^\perp$ give $4-k$
zero eigenvalues. Indeed the homogeneous Hessian annihilates both
$\ker A_P$ and $u$, and $u\notin\ker A_P$, so projection onto $u^\perp$
is injective on this kernel.  The remaining eigenvalue is determined by the trace and equals $\beta_k$ in \eqref{eq:alpha-beta}.
\end{proof}

If $u\in D$, then $k\le3$ almost everywhere.  Indeed, if four coordinates were positive, the unique negative coordinate would have magnitude $m$ and hence $s=m>r$ in the interior of the sign cell.  Thus $\det Q_H=0$ almost everywhere on $D$.

For a width-two body the antipodal curvature-radius operator is $2I-Q_H$.  Put
\[
 \Delta_k(u)=\det(2I-Q_H(u)).
\]
Proposition~\ref{prop:U4-spectrum} gives
\begin{equation}\label{eq:Deltas}
 \Delta_1=8,
 \qquad
 \Delta_2=4(2-\beta_2),
 \qquad
 \Delta_3=2(2-\alpha)(2-\beta_3).
\end{equation}
Pairing antipodal directions in the support-volume formula \cite[Section~5.1]{Schneider} and then scaling from width two to width one yields
\begin{equation}\label{eq:U4-spherical}
 \Vol(\Ufour)
 =\frac1{64}\sum_{k=1}^3
 \int_{D\cap\{\#\{u_i>0\}=k\}}
 (2-\sqrt2 r(u))\Delta_k(u)\,d\sigma(u).
\end{equation}

The coefficient $1/64=(1/4)\,2^{-4}$ combines the four-dimensional
support-volume factor with the change from width two to width one.
The integral can be reduced to one one-dimensional and two two-dimensional integrals.  On a fixed sign cell with $k$ positive and $l=5-k$ negative coordinates, write
\[
 u=(p,-q),\qquad
 p=\frac{m}{k}\one_k+\xi,
 \qquad
 q=\frac{m}{l}\one_l+\eta,
\]
with $\xi\perp\one_k$ and $\eta\perp\one_l$.  Put
\[
 z=m\sqrt{\frac5{kl}},
 \qquad
 x=\|\xi\|,
 \qquad
 y=\|\eta\|.
\]
The variable $z$ measures the common mean component of the two coordinate
groups; $x,y$ measure fluctuations within them. Thus $\theta$ below
allocates the remaining squared norm between these fluctuation spaces.
Then $z^2+x^2+y^2=1$.  For $k=2,3$ write
\[
 x=\sqrt{1-z^2}\cos\theta,
 \qquad
 y=\sqrt{1-z^2}\sin\theta,
 \qquad 0\le\theta\le\frac\pi2.
\]
The remaining angular integrations are positivity measures, for $j=2,3,4$ and $t\ge0$,
\[
 A_j(t)=\sigma_{j-2}\{\omega\in S(\one_j^\perp):\omega_i\ge-t\ \text{for all }i\}.
\]
With
\[
 m=z\sqrt{\frac{k(5-k)}5},
 \qquad
 r^2=\frac{5-k}{5}z^2+(1-z^2)\cos^2\theta,
\]
the exact reduction is
\begin{equation}\label{eq:U4-I123}
 \Vol(\Ufour)=I_1+I_2+I_3,
\end{equation}
where
\begin{equation}\label{eq:I1}
 I_1=
 \frac5{64}\int_{\sqrt{5/8}}^1
 8\left(2-\frac{2\sqrt2}{\sqrt5}z\right)
 \sqrt{1-z^2}\,
 A_4\!\left(\frac{z}{2\sqrt5\sqrt{1-z^2}}\right)\,dz,
\end{equation}
and, for $k=2,3$,
\begin{equation}\label{eq:Ik}
 I_k=\frac{\binom5k}{64}
 \int_0^1\int_0^{\pi/2}
 \mathbf{1}_{\{r^2\ge1/2\}}
 x^{k-2}y^{3-k}
 A_k\!\left(\frac{m}{kx}\right)
 A_{5-k}\!\left(\frac{m}{(5-k)y}\right)
 (2-\sqrt2r)\Delta_k(r,m)\,d\theta\,dz.
\end{equation}
Here $\mathbf{1}_{\{r^2\ge1/2\}}$ is an indicator function, and
$\Delta_k(r,m)$ denotes the expression in \eqref{eq:Deltas} evaluated
at $r,m$. On null parameter boundaries where an angular argument is
undefined, assign any finite value to the integrand; this does not affect
the integral.
The piecewise formulas for $A_2,A_3,A_4$ in Appendix~\ref{app:angular-v3} produce finitely many algebraic subdomains.  Splitting along those boundaries before interval evaluation removes the discontinuous indicator from the validated quadrature.  Directed Arb arithmetic on the resulting finite family gives the enclosure \eqref{eq:U4-current}.  The analytic reduction \eqref{eq:U4-I123} is exact; interval arithmetic enters only in the final evaluation.

\section{The two canonical raised Meissner bodies}\label{sec:RM}
Let $A,B,C,D$ be the vertices of a centered regular tetrahedron of edge length one.
For the coordinate witnesses below take
\[
A=\tfrac1{2\sqrt2}(1,1,1),\quad B=\tfrac1{2\sqrt2}(1,-1,-1),\quad
C=\tfrac1{2\sqrt2}(-1,1,-1),\quad D=\tfrac1{2\sqrt2}(-1,-1,1).
\]
Their Gram relations are
\begin{equation}\label{eq:tet-gram}
 X\cdot Y=
 \begin{cases}
 3/8,&X=Y,\\
 -1/8,&X\ne Y,
 \end{cases}
 \qquad X,Y\in\{A,B,C,D\}.
\end{equation}
Let $\Gamma_{XY}$ be the short circular edge of the Reuleaux tetrahedron joining $X$ and $Y$.  Denote by $M_F,M_V$ the two Meissner bodies preserving, respectively, the three arcs indexed by
\begin{equation}\label{eq:EF-EV}
 \mathcal E_F=\{AB,AC,AD\},
 \qquad
 \mathcal E_V=\{BC,BD,CD\}.
\end{equation}
The labels $F,V$ refer to the rounded edges: these form the face $BCD$
for $M_F$ and the star $AB,AC,AD$ at vertex $A$ for $M_V$.
Thus $\mathcal E_F,\mathcal E_V$ list the complementary retained arcs.
Their canonical raises are $K_F=\mathcal R(M_F)$ and $K_V=\mathcal R(M_V)$.
Write $K_{i,\pm}=K_\pm(M_i)$ for $i\in\{F,V\}$. When working in
$\R^4$, identify each tetrahedral vertex $X\in\{A,B,C,D\}$ with $(X,0)$.

\subsection{Noncongruence}\label{subsec:RM-noncongruence}
The section identity \eqref{eq:section} shows at once that $K_F$ and $K_V$ are different subsets in the fixed raising coordinates, because $M_F\ne M_V$.  To rule out an arbitrary ambient Euclidean congruence, we use a finite rigidity argument.

Set
\begin{equation}\label{eq:E}
 E=(0,0,0,\sqrt{5/8}).
\end{equation}
The five points $A,B,C,D,E$ form a regular four-simplex of edge length one contained in both $K_F$ and $K_V$.  Let
\[
 O=E/5.
\]
Its circumradius is $\sqrt{2/5}$.

\begin{lemma}[Circumsphere rigidity]\label{lem:circum-rigidity}
For $K\in\{K_F,K_V\}$ the unique minimum circumball is
\[
 \overline B_4(O,\sqrt{2/5}),
\]
and
\begin{equation}\label{eq:contact}
 K\cap\partial\overline B_4(O,\sqrt{2/5})=\{A,B,C,D,E\}.
\end{equation}
\end{lemma}

\begin{proof}
Both raised bodies have diameter one.  Jung's theorem in dimension four gives radius at most $\sqrt{2/5}$, while the contained regular four-simplex already has that circumradius.  The center is unique.  Indeed, if $P_1,\dots,P_5$ are the simplex vertices, then
\[
 \frac15\sum_{i=1}^5\|P_i-c\|^2=\frac25+\|c-O\|^2.
\]
Hence a radius-$\sqrt{2/5}$ ball containing the simplex is centered at $O$.

Write $v_i=P_i-O$.  Then
\[
 \sum_i v_i=0,
 \qquad
 \|v_i\|^2=\frac25,
 \qquad
 v_i\cdot v_j=-\frac1{10}\quad(i\ne j),
\]
and
\[
 \sum_i v_iv_i^{\mathsf T}=\frac12I_4.
\]
Let $x\in K$ lie on the circumsphere and put $w=x-O$.  Since every $P_i$ belongs to the diameter-one body $K$,
\[
 \|w-v_i\|\le1,
\]
so $a_i:=w\cdot v_i\ge-1/10$.  Moreover
\[
 \sum_i a_i=0,
 \qquad
 \sum_i a_i^2=\frac12\|w\|^2=\frac15.
\]
With $b_i=a_i+1/10\ge0$, one has
\[
 \sum_i b_i=\frac12,
 \qquad
 \sum_i b_i^2=\frac14.
\]
Thus
\[
 0=(\sum_i b_i)^2-\sum_i b_i^2=2\sum_{i<j}b_ib_j,
\]
so exactly one $b_j$ equals $1/2$ and all others vanish.  Hence $w=v_j$ and $x=P_j$.  This proves \eqref{eq:contact}.
\end{proof}

Every congruence $\Phi(K_F)=K_V$ must therefore fix $O$ and permute the five vertices.  If $v_P=P-O$, the Euclidean isometry associated with a permutation $\pi\in S_5$ is
\begin{equation}\label{eq:Tpi}
 \Phi_\pi(x)=O+L_\pi(x-O),
 \qquad
 L_\pi=2\sum_{P}v_{\pi(P)}v_P^{\mathsf T}.
\end{equation}
Both bodies have the common symmetry subgroup $G\cong S_3$ that fixes $A,E$ and permutes $B,C,D$.  Consequently the congruence problem depends only on the double coset $G\pi G$.  There are seven such double cosets, represented by
\begin{equation}\label{eq:double-cosets}
 \mathrm{id},\quad (DE),\quad (AB),\quad (AB)(DE),\quad (ABCDE),\quad (AEDCB),\quad (AE).
\end{equation}

Put
\[
 \lambda=\frac{\sqrt3}{2}-\frac{\sqrt2}{4}
\]
and define the central-section points
\[
 P_{AB}=(\lambda,0,0,0),\quad
 P_{CD}=(-\lambda,0,0,0),\quad
 P_{BC}=(0,0,-\lambda,0),\quad
 P_{BD}=(0,-\lambda,0,0).
\]
By the preserved-arc descriptions, $P_{AB}\in K_F$ and $P_{BC},P_{BD},P_{CD}\in K_V$.  For distinct $X,Y\in\{A,B,C,D\}$ let
\begin{equation}\label{eq:UXY}
 W_{XY}=\frac14X+\frac34Y+\frac{\sqrt3}{4}e_4.
\end{equation}
These points belong to both raised bodies.  Indeed, for $y=\frac14X+\frac34Y$ and every point $q$ in either Meissner input,
\[
 \|q-y\|^2
 =\frac14\|q-X\|^2+\frac34\|q-Y\|^2-\frac3{16}\|X-Y\|^2
 \le\frac{13}{16},
\]
so the canonical upper height is at least $\sqrt3/4$.

For the seven representatives in \eqref{eq:double-cosets}, direct substitution into \eqref{eq:Tpi} gives witness pairs $p_\pi\in K_F$, $q_\pi\in K_V$ with squared distance strictly greater than one after applying $\Phi_\pi$.  More precisely, set
\[
 \Lambda_0=\frac72-\sqrt6>1,
 \qquad
 \Lambda_1=\frac98+\frac{3\sqrt5-\sqrt{30}-\sqrt6}{16}>1.
\]
The certificates are
\begin{center}
\begin{tabular}{c|c|c|c}
\toprule
$\pi$ & $p_\pi\in K_F$ & $q_\pi\in K_V$ & $\|\Phi_\pi(p_\pi)-q_\pi\|^2$\\
\midrule
$\mathrm{id}$ & $P_{AB}$ & $P_{CD}$ & $\Lambda_0$\\
$(DE)$ & $P_{AB}$ & $W_{DC}$ & $\Lambda_1$\\
$(AB)$ & $P_{AB}$ & $P_{CD}$ & $\Lambda_0$\\
$(AB)(DE)$ & $W_{DB}$ & $P_{BC}$ & $\Lambda_1$\\
$(ABCDE)$ & $W_{DB}$ & $P_{BD}$ & $\Lambda_1$\\
$(AEDCB)$ & $W_{AB}$ & $P_{BC}$ & $\Lambda_1$\\
$(AE)$ & $W_{AC}$ & $P_{BD}$ & $\Lambda_1$\\
\bottomrule
\end{tabular}
\end{center}
If $\Phi_\pi(K_F)=K_V$, then both $\Phi_\pi(p_\pi)$ and $q_\pi$ would lie in the diameter-one body $K_V$, contradicting the last column.  We have proved:

\begin{theorem}\label{thm:RM-noncong}
The two canonical raised Meissner bodies are not congruent:
\[
 K_F\not\cong K_V.
\]
\end{theorem}

\subsection{Equality of volume: the positive half}\label{subsec:RM-positive}
For $0\le\rho\le1$ define the common four-vertex lens
\begin{equation}\label{eq:Qrho}
 Q_\rho=\bigcap_{Z\in\{A,B,C,D\}}\overline B_3(Z,\rho).
\end{equation}
For a tetrahedral edge $XY$, define the arc defect
\begin{equation}\label{eq:Dxy}
 D_{XY}(\rho)=\{x\in Q_\rho:\ \max_{p\in\Gamma_{XY}}\|x-p\|>\rho\}.
\end{equation}
If $\mathcal E$ is a set of edges, put
\begin{equation}\label{eq:SErho}
 S_{\mathcal E}(\rho)=Q_\rho\setminus\bigcup_{e\in\mathcal E}D_e(\rho).
\end{equation}
By \eqref{eq:height}, the horizontal slice at height $0\le s\le1$ of the canonical raise is
\begin{equation}\label{eq:slice-positive}
 K_{i,+}\cap\{x_4=s\}
 =S_{\mathcal E_i}(\sqrt{1-s^2})\times\{s\},
 \qquad i\in\{F,V\}.
\end{equation}

Write a point in barycentric coordinates
\[
 x=x(\lambda)=\lambda_AA+\lambda_BB+\lambda_CC+\lambda_DD,
 \qquad
 \lambda_A+\lambda_B+\lambda_C+\lambda_D=1.
\]
The barycentric coefficients are real and need not be nonnegative.
Sums indexed by $Z$ in this subsection and the next run over $A,B,C,D$.
From \eqref{eq:tet-gram},
\begin{equation}\label{eq:x-X}
 \|x-X\|^2
 =\frac12\sum_Z\lambda_Z^2+\frac12-\lambda_X.
\end{equation}
Define
\begin{equation}\label{eq:crho}
 c_\rho(x)=\frac12\sum_Z\lambda_Z^2+\frac12-\rho^2.
\end{equation}
Then
\begin{equation}\label{eq:Q-bary}
 x\in Q_\rho\quad\Longleftrightarrow\quad
 \lambda_X\ge c_\rho(x)\quad\text{for every }X.
\end{equation}

\begin{lemma}\label{lem:defect-negative}
If $x\in D_{XY}(\rho)$, then $\lambda_X<0$ and $\lambda_Y<0$.
\end{lemma}

\begin{proof}
By symmetry take $XY=AB$.  A point $p\in\Gamma_{AB}$ has barycentric coordinates with $\mu_C=\mu_D=-a$, $a\ge0$.  Put
\[
 \theta_A=\mu_A+a,
 \qquad
 \theta_B=\mu_B+a.
\]
The circular parametrization gives
\[
 0\le\theta_A,\theta_B\le1,
 \qquad
 \theta_A+\theta_B=1+4a.
\]
Using the Gram relations one obtains
\begin{equation}\label{eq:gap}
 \rho^2-\|x-p\|^2
 =\theta_A\lambda_A+\theta_B\lambda_B-c_\rho(x).
\end{equation}
If $\lambda_A\ge0$, the right side is nonnegative in all three possible cases $\lambda_B\ge0,c_\rho\le0$, $\lambda_B\ge0,c_\rho>0$, and $\lambda_B<0$, using respectively positivity, \eqref{eq:Q-bary}, and $c_\rho\le\lambda_B$.  Thus no $AB$ arc constraint can fail.  The same argument with $A,B$ interchanged proves the claim.
\end{proof}

\begin{lemma}\label{lem:two-negative}
If $x\in Q_\rho$ with $0\le\rho\le1$, at most two barycentric coordinates of $x$ are negative.
\end{lemma}

\begin{proof}
If, say, $\lambda_A,\lambda_B,\lambda_C<0$, then $\lambda_D>1$ and $\sum_Z\lambda_Z^2>1$.  Hence $c_\rho(x)>1-\rho^2\ge0$, contradicting \eqref{eq:Q-bary} for a negative coordinate.
\end{proof}

\begin{corollary}\label{cor:defects-disjoint}
The six sets $D_e(\rho)$ are pairwise disjoint.
\end{corollary}

\begin{proof}
For adjacent edges, Lemma~\ref{lem:defect-negative} would force at least three negative barycentric coordinates; for opposite edges it would force all four.  Both contradict Lemma~\ref{lem:two-negative}.
\end{proof}

Define
\[
 C(\rho)=Q_\rho\setminus\bigcup_eD_e(\rho),
\]
where the union is over all six tetrahedral edges.  Then
\begin{align}
 S_{\mathcal E_F}(\rho)&=C(\rho)\,\dot\cup\,D_{BC}(\rho)\,\dot\cup\,D_{BD}(\rho)\,\dot\cup\,D_{CD}(\rho),\label{eq:SF}\\
 S_{\mathcal E_V}(\rho)&=C(\rho)\,\dot\cup\,D_{AB}(\rho)\,\dot\cup\,D_{AC}(\rho)\,\dot\cup\,D_{AD}(\rho).\label{eq:SV}
\end{align}
The tetrahedral symmetry group is transitive on the six edges and preserves $Q_\rho$, so all six defects have equal volume.  Equations \eqref{eq:SF}--\eqref{eq:SV} therefore give equal three-dimensional slice volumes for every $s$.  Fubini yields
\begin{equation}\label{eq:positive-equality}
 \Vol(K_{F,+})=\Vol(K_{V,+}).
\end{equation}

\subsection{Equality of volume: the negative half}\label{subsec:RM-negative}
Lift the positive slice decomposition to four-dimensional defect towers:
\[
 C^+=\{(x,s):0\le s\le1,\ x\in C(\sqrt{1-s^2})\},
\]
\[
 D_e^+=\{(x,s):0\le s\le1,\ x\in D_e(\sqrt{1-s^2})\}.
\]
Thus, up to null boundaries,
\[
 K_{F,+}=C^+\,\dot\cup\,D_{BC}^+\,\dot\cup\,D_{BD}^+\,\dot\cup\,D_{CD}^+,
\]
\[
 K_{V,+}=C^+\,\dot\cup\,D_{AB}^+\,\dot\cup\,D_{AC}^+\,\dot\cup\,D_{AD}^+.
\]
For $S\subset\R^4$ put
\[
 \mathcal B(S)=\bigcap_{x\in S}\overline B_4(x,1),
\]
and define
\begin{equation}\label{eq:L0}
 L_0=\{x_4\le0\}\cap\mathcal B(C^+),
\end{equation}
\begin{equation}\label{eq:Fe}
 F_e=L_0\setminus\mathcal B(D_e^+).
\end{equation}
Then
\begin{align}
 K_{F,-}&=L_0\setminus(F_{BC}\cup F_{BD}\cup F_{CD}),\label{eq:KFminus}\\
 K_{V,-}&=L_0\setminus(F_{AB}\cup F_{AC}\cup F_{AD}).\label{eq:KVminus}
\end{align}
We prove that the six forbidden regions are pairwise disjoint.
The quantity $\mu_{XY}$ below is the minimum of a barycentric linear
expression along the retained arc. The function $\mathcal H_R$ is a squared
height: it describes the top of a vertical fibre of the relevant tower,
where distance from a point in the negative half is largest.

For an edge $XY$ and negative numbers $\xi,\zeta$, set
\begin{equation}\label{eq:mu}
 \mu_{XY}(\xi,\zeta)
 =-\frac12\left(\xi+\zeta+\sqrt{9\xi^2+6\xi\zeta+9\zeta^2}\right).
\end{equation}
The arc-gap minimization used in the positive-half proof gives
\begin{equation}\label{eq:min-gap}
 \min_{p\in\Gamma_{XY}}(\theta_X(p)\lambda_X+\theta_Y(p)\lambda_Y)
 =\mu_{XY}(\lambda_X,\lambda_Y)
 <\min\{\lambda_X,\lambda_Y\}
\end{equation}
when $\lambda_X,\lambda_Y<0$.

Let $e_R$ denote the unit vector of the four-dimensional barycentric
coefficient space associated with vertex $R$. For a barycentric vector $\lambda$ of sum one and an endpoint $R\in\{X,Y\}$ of minimal coordinate, define
\begin{equation}\label{eq:UR}
 \mathcal H_R(\lambda)=\frac12-\frac12\sum_Z\lambda_Z^2+\lambda_R
 =1-\frac12\|\lambda-e_R\|^2.
\end{equation}
If $\mathcal H_R(\lambda)\ge0$, the corresponding point
\[
 p_R(\lambda)=(x(\lambda),\sqrt{\mathcal H_R(\lambda)})
\]
is the top of the relevant defect tower branch.  For a lower point, distance to a fixed vertical fibre increases with height, so every lower violation is witnessed at such a top.

\begin{lemma}[Opposite-edge sign]\label{lem:opposite-edge}
If $z=(x(\eta),-\tau)\in F_{XY}$ and $ZW$ is the edge opposite to $XY$, then
\[
 \eta_Z<0,\qquad \eta_W<0.
\]
\end{lemma}

\begin{proof}
We prove the contrapositive for $Z$.  Assume $\eta_Z\ge0$.  Consider a defect-top branch with
\[
 \lambda_X\le\lambda_Y<0,
 \qquad
 \lambda_X=-a,
 \quad
 \lambda_Y=-b,
 \quad
 a\ge b>0,
\]
and active endpoint $R=X$.  The condition $\mathcal H_X(\lambda)\ge0$ implies the reserve inequalities
\begin{equation}\label{eq:reserve}
 \lambda_Z>3b,
 \qquad
 \lambda_W>3b.
\end{equation}
Indeed, if $\lambda_Z\le3b$, writing $a=b+u$ and $\lambda_Z=3b-v$ with $u,v\ge0$, the sum-one condition gives $\lambda_W=1+u-b+v$ and direct expansion yields $\|\lambda-e_X\|^2>2$, contradicting $\mathcal H_X\ge0$.

Set
\[
 d_Z=e_X+e_Y-3e_Z+e_W,
 \qquad
 \lambda(t)=\lambda+td_Z,
 \qquad 0\le t\le b.
\]
The sum of coordinates and the active $X$-branch are preserved.  By \eqref{eq:reserve}, the opposite coordinates remain nonnegative.  At $t=b$ one has $\lambda_Y(b)=0$, hence the terminal top lies in the common core $C^+$ by Lemma~\ref{lem:defect-negative}.  Moreover
\[
 \frac{d}{dt}\mathcal H_X(\lambda(t))=4\lambda_Z(t)>0.
\]
For the lower point $z$, the squared distance to the branch top is
\[
 \Psi_X(\lambda;z)
 =\frac12\sum_R\eta_R^2+\tau^2+\frac12+(e_X-\eta)\cdot\lambda
 +2\tau\sqrt{\mathcal H_X(\lambda)}.
\]
Since $(e_X-\eta)\cdot d_Z=4\eta_Z\ge0$, the distance does not decrease as the path moves toward the terminal core top.  The terminal top belongs to $C^+$ and $z\in L_0$, so its distance from $z$ is at most one.  Therefore the original top is also at distance at most one, contradicting $z\in F_{XY}$.  The same argument applies to $W$ and to the branch with active endpoint $Y$.
\end{proof}

\begin{corollary}\label{cor:Fe-disjoint}
The six forbidden regions $F_e$ are pairwise disjoint.
\end{corollary}

\begin{proof}
A point of $L_0$ projects to a point of a lens $Q_{\sqrt{1-\tau^2}}$, so Lemma~\ref{lem:two-negative} allows at most two negative barycentric coordinates.  If two forbidden regions correspond to adjacent edges, Lemma~\ref{lem:opposite-edge} forces at least three negative coordinates; if they correspond to opposite edges, it forces all four.  Both cases are impossible.
\end{proof}

The tetrahedral group preserves $C^+$ and $L_0$ and acts transitively on the six edges.  Hence the six forbidden regions have equal four-dimensional volume.  Equations \eqref{eq:KFminus}--\eqref{eq:KVminus} and Corollary~\ref{cor:Fe-disjoint} give
\begin{equation}\label{eq:negative-equality}
 \Vol(K_{F,-})=\Vol(K_{V,-}).
\end{equation}
Combining \eqref{eq:positive-equality} and \eqref{eq:negative-equality} proves the second half of Theorem~\ref{thm:RM-pair-intro}.

\begin{theorem}\label{thm:RM-equal}
The two canonical raised Meissner bodies have exactly equal four-dimensional volume:
\[
 \Vol(K_F)=\Vol(K_V).
\]
Together with Theorem~\ref{thm:RM-noncong}, they are noncongruent equal-volume bodies of constant width one.
\end{theorem}

\section{Validated volume certificates}\label{sec:certificates}
\subsection{Upper bound for \texorpdfstring{$U_4$}{U4}}
For the separator theorem, the available uniform-grid Arb record already
gives the sufficient enclosure
\begin{equation}\label{eq:U4-bound}
 0.2218338853720453<\Vol(\Ufour)<0.2218382994641744<T.
\end{equation}
The ten algebraic pieces consist of three pieces for $I_1$, five for
$I_2$, and two for $I_3$. This run uses \texttt{python-flint}~0.9.0 at
$60$ decimal digits: $2^{20}$ intervals per one-dimensional piece and
$4096^2$ boxes per two-dimensional piece. A centred first-derivative
enclosure is used where regular; natural interval evaluation covers
boundary and derivative-singular boxes. Exact dyadic endpoint records
are summed outwards.

The sharper enclosure \eqref{eq:U4-current} is reproduced by a hybrid
refinement at $50$ decimal digits: six pieces are integrated in one
dimension, three two-dimensional enclosures are reused, and the
remaining piece is refined by $4\times4$ inside fallback cells of a
$4096^2$ grid. The returned production records and local verification
scope are specified in Appendix~\ref{app:repro}; the stronger decimal
precision is not needed for \eqref{eq:U4-bound}.

\subsection{Raised Meissner lower and upper bounds}
A rational inner polytope with $105654$ certified vertices and $708899$ boundary tetrahedra gives
\begin{equation}\label{eq:RM-lower}
 \Vol(\RM)\ge
 \frac{36415211368949752100591187\sqrt2}
 {192\cdot1048576^4}
 =0.22186916613238737325\ldots>T.
\end{equation}
Qhull supplies a candidate tetrahedron list. Membership is checked
separately against complete circular arcs and negative-half inner balls.
The boundary audit checks distinct, nondegenerate tetrahedra; incidence
two at every triangle; a connected facet-dual graph; cyclic edge links;
and connected vertex links of Euler characteristic two. Together these
checks give a closed connected PL three-manifold, rather than merely a
list of positive determinants. Integer orientation tests verify local
convexity at all $814553$ edges; the recorded run has no unsupported
planar edge links. The finite realization is bounded, so Rybnikov's
local-to-global theorem \cite[Theorem~8]{Rybnikov} identifies it as a
convex boundary. An exact positive barycentric witness places the origin
inside, and determinant summation gives \eqref{eq:RM-lower}.

An independent validated outer computation gives
\begin{equation}\label{eq:RM-upper}
 \Vol(\RM)\le0.222595179568435.
\end{equation}

\subsection{How the raised-body upper bounds are certified}
For a unit ball centred at $c$ and containing the origin, the radial upper
root in a unit direction $u$ is
\[
 R_c(u)=c\cdot u+\sqrt{(c\cdot u)^2+1-\|c\|^2}.
\]
If the raised body is contained in that ball, its radial function is at
most $R_c$. On the positive half, centres come from the complete defining
arcs; on the negative half they are certified points of the positive half.
Choose one valid centre $c$ on each parameter box and keep it fixed
throughout that box, including when taking derivatives; the hemisphere
sign and chamber multiplier are fixed there as well. Taking a
finite set of constraints enlarges the intersection, so it yields an upper
bound even when the selected centre is not the true active centre.

In a spatial symmetry chamber use
\[
\chi(a,s)=1+a^2(1+s^2),\qquad
u_\pm=\left(\frac{2q(1,a,as)}{(1+q^2)\sqrt{\chi(a,s)}},
\ \pm\frac{1-q^2}{1+q^2}\right),
\]
with $(a,s,q)\in[0,1]\times[-1,1]\times[0,1]$.
Here $u_\pm=u_\pm(a,s,q)$, and $v=(1,a,as)/\sqrt{\chi(a,s)}$ is a spatial unit direction and
$q=\tan(\phi/2)$, where $u_\pm=(\sin\phi\,v,\pm\cos\phi)$.
The area factors are
\[
 d\sigma_2(v)=\frac{a}{\chi(a,s)^{3/2}}\,da\,ds,\qquad
 \sin^2\phi\,d\phi=\frac{8q^2}{(1+q^2)^3}\,dq.
\]
The first follows by differentiating $v$ and taking its cross product;
the second follows from the half-angle identities. The box integrand has the form
\[
F_{c,\pm}(a,s,q)=\frac{\kappa R_c(u_\pm)^4aq^2}{\chi(a,s)^{3/2}(1+q^2)^3}.
\]
Here $\kappa=48$ for the $24$ spatial chamber images of $K_U$.
For the raised Meissner body four signed chamber representatives are
integrated separately, each with $\kappa=12$ for six permutation images.
Thus $\kappa=24\cdot8/4=48$ or $6\cdot8/4=12$, respectively.

On a parameter box $B$ with side lengths $\ell_a,\ell_s,\ell_q$, two-point Gauss
quadrature in each variable gives
\[
\begin{aligned}
\int_B F_{c,\pm}&\le Q_B^\uparrow+
\frac{\ell_s\ell_q\ell_a^5\mathcal M_a+
\ell_a\ell_q\ell_s^5\mathcal M_s+\ell_a\ell_s\ell_q^5\mathcal M_q}{4320},\\
\mathcal M_j&\ge\sup_B|\partial_j^4F_{c,\pm}|,
\qquad j\in\{a,s,q\}.
\end{aligned}
\]
Here $Q_B^\uparrow$ encloses the tensor-product Gauss sum for the
fixed $c$ and sign on $B$, and $\mathcal M_j$ bounds the corresponding
fourth partial derivative. The constant is the one-dimensional
two-point Gauss remainder constant.
Telescoping the three integrations and using positive quadrature weights
gives the displayed estimate. Interval Taylor arithmetic bounds the fourth
derivatives on the whole box. Nodes, square roots, centres, Jacobians,
weights and additions are enclosed outwards; enclosing only the final
sum would not suffice. The dyadic box upper endpoints are accumulated
with integer arithmetic, and the box tree is checked to cover its domain.

The recorded hardened upper sums are
\[
\begin{aligned}
V_{\mathrm{RM}}^{\mathrm{up}}&=\frac{538202119804071468248419}{2417851639229258349412352}
 <0.222595179568435,\\
V_{K_U}^{\mathrm{up}}&=\frac{2155448166585847858684765}{9671406556917033397649408}
 <0.222868116845350.
\end{aligned}
\]
They satisfy $\Vol(\RM)\le V_{\mathrm{RM}}^{\mathrm{up}}$ and
$\Vol(\KU)\le V_{K_U}^{\mathrm{up}}$. These are the endpoints used in
the present comparison, replacing the
earlier displayed upper estimates in the working record.

\subsection{Raised \texorpdfstring{$U_3$}{U3} and Body 5}
The hardened comparison certificate for the canonical raise of $U_3$ gives
\begin{equation}\label{eq:KU-bounds}
 0.222628250<\Vol(\KU)\le0.222868116845350.
\end{equation}
The independent directed-rounding certificate for Body 5 gives, with endpoints rounded outwards,
\begin{equation}\label{eq:B5-bounds}
 0.222877646477730<\Vol(\Bfive)<0.222991176426990.
\end{equation}
Consequently
\begin{equation}\label{eq:RM-KU-B5}
 \Vol(\RM)<\Vol(\KU)<\Vol(\Bfive).
\end{equation}
Indeed, the adjacent certified separations are
\[
 0.222595179568435
 <0.222628250
\]
and
\[
 0.222868116845350
 <0.222877646477730.
\]

\paragraph{Geometry behind the other two enclosures.}
The raised-$U_3$ lower certificate uses a cap-and-chamber simplicial fan
at mesh parameter $N_{\mathrm{mesh}}=80$, with $800442$ endpoint records per half. Positive-half
endpoints satisfy all six elliptical arc constraints, including the
interval interpolation error between tested arc parameters. Negative-half
endpoints satisfy rigorous witness-ball inequalities. Integer ray
determinants and rational radii then give a lower volume sum. This inner
construction is distinct from the common fan in Appendix~\ref{sec:fan}.
In the final compact record each endpoint is $s v/2^{42}$, with integer
$s$ and a prescribed integer ray $v$; the arc grid has $2048$ intervals.
The older \texttt{n80} JSON uses interval determinants and reports a
different endpoint. It is not the source of the final bound
\eqref{eq:KU-bounds}. The quartic/Bernstein adapter in
Appendix~\ref{sec:adapters} belongs to the common-fan route, not to this
sampled-arc certificate.

For Body~5, the divergence theorem writes volume as a sum over the
parametrized boundary pieces:
\[
 \Vol(K)=\frac14\int_{\partial K}\langle x,n(x)\rangle\,dS(x).
\]
Here $n(x)$ is the outward unit normal and $dS$ is boundary surface
measure. Using the boundary strata generated by the six spherical patches, four
inherited apex arcs, six new base arcs, four base vertices and the apex,
respectively, the signed flux decomposition is
\begin{equation}\label{eq:B5-flux}
 \Vol(\Bfive)=\tfrac14\bigl(
 6I_f+4I_a+6I_b+4I_v+I_E\bigr).
\end{equation}
The subscripts $f,a,b,v,E$ mean face, apex arc, base arc, base vertex,
and apex, respectively. Each $I$ is the outward-normal flux over a
corresponding smooth boundary piece; the multiplicities in the formula
count congruent pieces. These are not integrals over the lower-dimensional
generating strata themselves.
Their boundaries have zero surface measure. Appendix~\ref{app:body5}
gives a representative kernel and the apex remainder bound; the
supplementary code supplies all transformed kernels. The recorded
certificate uses a $64\times64$ face grid, $1024$ subintervals on each of
two arc types, a $128\times128$ base-vertex grid, and a truncated moment
calculation with a bounded tail for the remaining apex term. Basic
binary64 operations are expanded outwards; square-root endpoints are
checked by exact rational squaring, and arctangent and $\pi$ are enclosed
by explicit series. Thus the deterministic point estimate
$0.2229277265$ is supplemented by the enclosure \eqref{eq:B5-bounds}.

\subsection{\texorpdfstring{$M_4$}{M4}}
For width one,
\begin{equation}\label{eq:M4-exact}
 \Vol(\Mfour)
 =\frac{\pi}{32}\bigl[(24-11\sqrt2)\pi-24\bigr]
 \approx0.2480396734.
\end{equation}
Write $L_{K,k}$ for the common-fan lower bound for a width-one body
$K$ at refinement level $k$ (Appendix~\ref{sec:fan}); $M_4$ and
$\mathrm{AMO}$ in this subscript abbreviate $\Mfour$ and $\PAMO$.
The common rational fan already gives the independent lower certificate
\begin{equation}\label{eq:M4-common}
 L_{M_4,3}=0.233244525156270\ldots>T.
\end{equation}

\subsection{The AMO peabody}
A separate interval-domain computation places the width-one AMO body near
\[
 \Vol(\PAMO)\approx0.22447501476943.
\]
More importantly for the common method, the uniform level-$5$ certificate contains $87552$ rays and $524288$ cells and has independent-verifier value
\begin{equation}\label{eq:AMO-k5}
 L_{\mathrm{AMO},5}=0.222097827053789\ldots>T.
\end{equation}
Hence
\[
 \Vol(\Ufour)<T<L_{\mathrm{AMO},5}\le\Vol(\PAMO).
\]

\subsection{What the common fan adds}
The uniform level-$5$ records contain $87552$ rays and $524288$ cells:
\[
\begin{array}{c|c|c}
K&L_{K,5}\text{ (decimal display)}&L_{K,5}>T\\\hline
\Bfive&0.221864682307840&\text{yes}\\
\KU&0.219885140191584&\text{no}\\
\RM&0.219660269719997&\text{no}.
\end{array}
\]
Together with $M_4$ and AMO, Body~5 thus has a common-fan lower bound
above $T$. The two raised entries do not cross $T$ in this computation;
their completed comparisons use the body-specific certificates above.
Refining a directional mesh does not enlarge a fixed family of interior
witness balls. Consequently a modest fan bound does not contradict a
sharper lower bound obtained with a different inner construction.

\section{Proof of the comparison theorem}\label{sec:main-proof}
\begin{proof}[Proof of Theorem~\ref{thm:main-separator}]
Equation \eqref{eq:U4-bound} gives $\Vol(\Ufour)<T$.  The raised Meissner lower bound \eqref{eq:RM-lower}, the raised-$U_3$ lower bound in \eqref{eq:KU-bounds}, the Body~5 lower bound in \eqref{eq:B5-bounds}, the common AMO certificate \eqref{eq:AMO-k5}, and the exact formula \eqref{eq:M4-exact} all lie strictly above $T$.  This proves \eqref{eq:main-separator}.

For the stronger chain \eqref{eq:five-chain}, combine the raised Meissner outer bound \eqref{eq:RM-upper} with the lower endpoint in \eqref{eq:KU-bounds}, then combine the upper endpoint in \eqref{eq:KU-bounds} with the lower endpoint in \eqref{eq:B5-bounds}.  Finally the Body~5 upper endpoint is far below the exact value \eqref{eq:M4-exact}.  The first inequality follows from $\Vol(\Ufour)<T<\Vol(\RM)$.
\end{proof}

\begin{remark}[Numerical ordering beyond the certified chain]
The interval and high-accuracy computations suggest a complete numerical ordering of all explicit candidates considered here, including the direct AMO peabody.  Only the inequalities proved above are asserted as theorem-level statements; no adjacent placement of $\PAMO$ is inferred merely from decimal approximations.
\end{remark}

\appendix
\section{Details of the \texorpdfstring{$U_4$}{U4} low-dimensional reduction}
\label{app:angular-v3}

This appendix supplies the calculations compressed in
equations~\eqref{eq:U4-I123}--\eqref{eq:Ik}: the sign-cell measure disintegration,
the angular positivity factors $A_2,A_3,A_4$, and the measure factors in the final reduced integrals.

\subsection{Sign-cell coordinates and spherical measure}

Fix a positive index set of cardinality $k$ and put $l=5-k$.  After listing
the positive coordinates first, write
\[
u=(p,-q),\qquad
p\in(0,\infty)^k,\quad q\in(0,\infty)^l,
\qquad \sum_i p_i=\sum_jq_j=m,
\]
and decompose
\[
p=\frac{m}{k}\one_k+\xi,
\qquad
q=\frac{m}{l}\one_l+\eta,
\qquad
\xi\perp\one_k,
\quad
\eta\perp\one_l.
\]
Define the unit mean direction
\[
e_0
=\sqrt{\frac{kl}{5}}
\left(\frac1k\one_k,-\frac1l\one_l\right).
\]
The spaces $\mathbb Re_0$, $\one_k^\perp$, and $\one_l^\perp$ are mutually
orthogonal, and therefore
\[
u=ze_0+(\xi,-\eta),
\qquad
z=m\sqrt{\frac5{kl}}.
\]
With $x=\|\xi\|$ and $y=\|\eta\|$, the unit-sphere condition is
\[
z^2+x^2+y^2=1.
\]
For $k=2,3$ write
\[
\xi=x\omega,
\qquad
\eta=y\nu,
\qquad
\omega\in S(\one_k^\perp),
\quad
\nu\in S(\one_l^\perp),
\]
with
\[
x=\sqrt{1-z^2}\cos\theta,
\qquad
y=\sqrt{1-z^2}\sin\theta,
\qquad 0\le\theta\le\frac\pi2.
\]

\begin{lemma}[Sign-cell spherical measure]
\label{lem:sign-cell-measure-journal}
For $k=2,3$,
\[
\boxed{
d\sigma
=x^{k-2}y^{l-2}\,dz\,d\theta\,
d\sigma_{k-2}(\omega)\,d\sigma_{l-2}(\nu).
}
\]
For $k=1$, with $l=4$ and $y=\sqrt{1-z^2}$,
\[
\boxed{
d\sigma=y\,dz\,d\sigma_2(\nu).
}
\]
\end{lemma}

\begin{proof}
Use the orthogonal decomposition
\[
H_4\cong\mathbb Re_0\oplus\one_k^\perp\oplus\one_l^\perp.
\]
Use capital letters $Z,X,Y$ for the ambient coordinates, reserving
$z,x,y$ for their unit-sphere values. Euclidean polar coordinates in
the last two factors give the Lebesgue volume element
\[
dV_4=X^{k-2}Y^{l-2}\,dZ\,dX\,dY\,
d\sigma_{k-2}(\omega)d\sigma_{l-2}(\nu).
\]
Introduce an ambient radial variable $\rho$ by
\[
Z=\rho z,\qquad
X=\rho x=\rho\sqrt{1-z^2}\cos\theta,\qquad
Y=\rho y=\rho\sqrt{1-z^2}\sin\theta.
\]
The absolute Jacobian of $(\rho,z,\theta)\mapsto(Z,X,Y)$ is $\rho^2$.
Since $k+l=5$, the factor $X^{k-2}Y^{l-2}$ contributes one further power of
$\rho$, so the total radial factor is $\rho^3$. Comparison with
$dV_4=\rho^3d\rho\,d\sigma$ proves the first formula.  For $k=1$ the
unit sphere is $(z,\nu)\mapsto(z,\sqrt{1-z^2}\,\nu)$ in
$\mathbb Re_0\oplus\R^3$, whose induced area factor is
$\sqrt{1-z^2}=y$.
\end{proof}

\subsection{Angular positivity measures}

For the explicit threshold formulas we use the same closed endpoint
convention as in the main text:
\[
A_j(t)=\sigma_{j-2}
\{\omega\in S(\one_j^\perp):\omega_i\ge-t\text{ for every }i\}.
\]
The resulting open and closed sign-cell partitions differ only on null
sets of $S(H_4)$. At a threshold, however, the zero-dimensional measure
$A_2$ uses the stated closed convention; individual points have positive
$\sigma_0$-measure.

For $j=2$, the sphere in $\one_2^\perp$ consists of the two points
$\pm(1,-1)/\sqrt2$.  Both directions satisfy the closed coordinate inequalities exactly when
$t\ge1/\sqrt2$, so
\[
A_2(t)=0\quad(t<1/\sqrt2),
\qquad A_2(t)=2\quad(t\ge1/\sqrt2).
\]

For $j=3$, $S(\one_3^\perp)$ is a unit circle.  The condition
$\omega_i<-t$ cuts out an open arc centered at the normalized projection of
$-e_i$ to $\one_3^\perp$.  Since that projection has norm $\sqrt{2/3}$,
the forbidden condition is
\[
\omega\cdot v_i> \sqrt{3/2}\,t.
\]
The three centers are separated by $2\pi/3$.  For
$1/\sqrt6\le t<\sqrt{2/3}$ the forbidden arcs are disjoint and each has
length $2\arccos(\sqrt{3/2}\,t)$.  Below $1/\sqrt6$ they cover the circle;
above $\sqrt{2/3}$ they are empty.  Hence
\[
A_3(t)=
\begin{cases}
0,&0\le t<1/\sqrt6,\\
2\pi-6\arccos(\sqrt{3/2}\,t),
&1/\sqrt6\le t<\sqrt{2/3},\\
2\pi,&t\ge\sqrt{2/3}.
\end{cases}
\]

The case $j=4$ is two-dimensional.  Put
\[
c=\frac{2t}{\sqrt3}.
\]
The normalized projections
\[
v_i=-\frac{P_{\one_4^\perp}e_i}{\|P_{\one_4^\perp}e_i\|}
\]
form the vertices of a regular tetrahedron on $S^2$:
$v_i\cdot v_j=-1/3$ for $i\ne j$.  The forbidden set
$\{\omega_i<-t\}$ is therefore the open spherical cap
\[
C_i(c)=\{\omega\in S^2:\omega\cdot v_i>c\}.
\]
For $0\le c\le1$ its area is $2\pi(1-c)$.  Thus $A_4(t)$ is the area of the complement of
four congruent tetrahedrally arranged caps.

The complement is nonempty exactly for $c\ge1/3$.  Indeed, if
$\omega_i\ge-t$ for all four coordinates, then the limiting configuration at
first contact has three coordinates equal to $-t$ and the fourth equal to
$3t$; the unit-norm condition is $12t^2=1$, equivalently $c=1/3$.
For $c\ge1/3$ there are no positive-area triple cap intersections.  For $c<1$, two caps have a positive-area intersection precisely when
their angular radius $\alpha=\arccos c$ satisfies
$2\alpha>\gamma$, where
$\gamma=\arccos(-1/3)$ is the tetrahedral center distance.  Since
\[
\cos(\gamma/2)=\sqrt{\frac{1+\cos\gamma}{2}}=\frac1{\sqrt3},
\]
pairwise lenses occur exactly for $c<1/\sqrt3$.

It remains to compute the area $L(c)$ of one pairwise lens.  Let
$1/3\le c\le1/\sqrt3$.  Spherical trigonometry for the triangle formed by
the two cap centers and one intersection point gives
\[
\phi=
\arccos\!\left(\frac{\sqrt2c}{\sqrt{1-c^2}}\right),
\qquad
\psi=
\arccos\!\left(\frac{c^2+1/3}{1-c^2}\right).
\]
Each boundary arc is an arc of a small circle of Euclidean radius
$\sqrt{1-c^2}$ and has length $2\phi\sqrt{1-c^2}$.  With the orientation
induced from the lens, its geodesic curvature has magnitude
$c/\sqrt{1-c^2}$.  Hence the two boundary arcs contribute total geodesic
curvature $4c\phi$.  The two corner contributions in Gauss--Bonnet reduce
to the angle term $2\psi$, and since the unit sphere has Gaussian curvature
one, Gauss--Bonnet yields
\begin{equation}\label{eq:lens-v3}
L(c)=2\psi-4c\phi
=2\arccos\!\left(\frac{c^2+1/3}{1-c^2}\right)
-4c\arccos\!\left(\frac{\sqrt2c}{\sqrt{1-c^2}}\right).
\end{equation}
Inclusion--exclusion now gives
\[
A_4(t)
=4\pi-4\cdot2\pi(1-c)+6L(c)
=8\pi c-4\pi+6L(c)
\]
for $1/3\le c<1/\sqrt3$.  When $1/\sqrt3\le c<1$ the lenses are absent,
so $A_4(t)=8\pi c-4\pi$; for $c\ge1$ all forbidden caps are empty and
$A_4(t)=4\pi$.  This proves the piecewise formula used in the main text.

\section{A common rational simplicial-fan lower bound}\label{sec:fan}
\subsection{The cross-polytope fan}
Let
\begin{equation}\label{eq:C4}
 C_4=\conv\{\pm e_1,\pm e_2,\pm e_3,\pm e_4\}\subset\R^4.
\end{equation}
Its boundary has sixteen tetrahedral facets
\[
 \conv\{\varepsilon_1e_1,\varepsilon_2e_2,\varepsilon_3e_3,\varepsilon_4e_4\},
 \qquad \varepsilon_i\in\{\pm1\}.
\]
The positive hull of each facet is the corresponding orthant.  Hence the cones over these sixteen facets cover $\R^4$ and have pairwise disjoint interiors.

Each tetrahedron is refined by the standard edge-midpoint subdivision.  If its vertices are $v_1,v_2,v_3,v_4$, insert the six edge midpoints $m_{ij}=(v_i+v_j)/2$.  The four corner tetrahedra are separated from a central octahedron; splitting the octahedron along one fixed opposite-vertex diagonal gives four further tetrahedra.  Thus each parent tetrahedron is replaced by eight children.  On a common face of two parent tetrahedra, the induced subdivision is the same triangular midpoint subdivision, so the refined triangulation is conforming.

After $k$ refinements, every boundary vertex has denominator $s_k=2^k$.  Write a ray vertex as $\widetilde u_i=u_i/s_k$ with $u_i\in\Z^4$.  The cones over the refined tetrahedra again form a complete simplicial fan.

\begin{proposition}[Fan counts]\label{prop:fan-count}
Let $V_k,E_k,F_k$ denote the number of vertices, edges, and tetrahedra in the level-$k$ triangulation of $\partial C_4$.  Then
\[
 V_0=8,\qquad E_0=24,\qquad F_0=16,
\]
and
\begin{equation}\label{eq:fan-rec}
 V_{k+1}=V_k+E_k,
 \qquad
 F_{k+1}=8F_k,
 \qquad
 E_k=V_k+F_k.
\end{equation}
Consequently
\[
\begin{array}{c|r|r}
 k&V_k&F_k\\\hline
2&192&1024\\
3&1408&8192\\
4&11008&65536\\
5&87552&524288\\
6&699392&4194304.
\end{array}
\]
\end{proposition}

\begin{proof}
Every old edge contributes one new midpoint vertex and no other new vertices are created, giving $V_{k+1}=V_k+E_k$.  Each old tetrahedron gives eight children.  For a triangulation of $S^3$, every triangular face belongs to exactly two tetrahedra, so $f_2=2F_k$.  Euler's relation $V_k-E_k+f_2-F_k=0$ gives $E_k=V_k+F_k$.
\end{proof}

\subsection{The determinant identity}
The four-dimensional cross-polytope has volume
\begin{equation}\label{eq:C4-volume}
 \Vol(C_4)=\frac{2^4}{4!}=\frac{16}{24}.
\end{equation}
Because the coned refined tetrahedra partition $C_4$,
\begin{equation}\label{eq:det-audit}
 \sum_{C=(i_1,i_2,i_3,i_4)}
 \left|\det(u_{i_1},u_{i_2},u_{i_3},u_{i_4})\right|
 =16s_k^4.
\end{equation}
This identity is an exact audit of the reconstructed fan.  It is not, by itself, a substitute for proving that an arbitrary list of cells is a conforming triangulation; coverage and non-overlap come from the recursive construction above.

\subsection{Certified radial endpoints and the lower bound}
Let $K\subset\R^4$ be a convex body containing the origin.  Let $A:\R^4\to\R^4$ be the invertible linear coordinate map used for the body and set $J=|\det A|$. Fix a positive integer denominator $D$. On each fan ray choose an integer radial multiplier $r_i\ge0$ and define
\begin{equation}\label{eq:endpoint}
 p_i=A\left(\frac{r_i}{Ds_k}u_i\right).
\end{equation}
Assume that every $p_i$ has been rigorously certified to belong to $K$.

\begin{proposition}[Exact inscribed-simplex bound]\label{prop:inscribed-bound}
For every fan cell $C=(i_1,i_2,i_3,i_4)$,
\[
 \conv\{0,p_{i_1},p_{i_2},p_{i_3},p_{i_4}\}\subset K.
\]
The interiors of these simplices are pairwise disjoint, and
\begin{equation}\label{eq:LK}
 L_K=
 \frac{J}{24(Ds_k)^4}
 \sum_C
 \left|\det(u_{i_1},u_{i_2},u_{i_3},u_{i_4})\right|
 \prod_{j=1}^4 r_{i_j}
 \le\Vol(K).
\end{equation}
\end{proposition}

\begin{proof}
Each simplex is contained in $K$ by convexity.  It is also contained in the cone over the corresponding fan cell, and distinct cone interiors are disjoint.  Formula \eqref{eq:LK} is the exact four-simplex determinant formula summed over the cells.
\end{proof}

When $J\in\Q$, \eqref{eq:LK} is rational.  If $L_K=N/Q$ with integers $N,Q$ and $Q>0$, the comparison $L_K>T$ is the integer inequality
\begin{equation}\label{eq:integer-threshold}
 20000N-4437Q>0.
\end{equation}
When $J$ contains a fixed quadratic radical, the sign is first determined and the final comparison is reduced to an integer inequality after squaring.  No rounded decimal is proof data.

\subsection{Uniform and adaptive refinements}
The preceding construction is the uniform refinement.  The adaptive variant refines selected leaf tetrahedra, together with the conforming closure required on shared faces.  The verifier reconstructs the resulting nonuniform simplicial complex from the refinement tree, checks face matching, and repeats the same determinant audit.  Proposition~\ref{prop:inscribed-bound} then applies without change.  The adaptive strategy affects efficiency, not the proof kernel.

\section{Exact endpoint certificates}\label{sec:adapters}
The fan and determinant calculation are common to all bodies.  Only the proof of $p_i\in K$ depends on the geometry of the candidate.

\subsection{\texorpdfstring{$M_4$}{M4}}
Membership of $p$ in the width-one body $\Mfour$ is tested by
$2p\in M_4^{(2)}$ in the Cartesian description \eqref{eq:Mn}, namely
\[
 \|(2p)_+\|^2+(\|(2p)_-\|+\sqrt2)^2\le4.
\]  After fixing the sign pattern of the rational endpoint and clearing denominators, the inequality becomes an exact integer comparison.  No root isolation or floating convex-hull computation is required.

\subsection{Raised Meissner body}
For the positive half, the preserved-edge description gives three circular-arc constraints.  For a circular parametrization
$\gamma(t)=c+a\cos t+b\sin t$ with $a\perp b$ and
$\|a\|=\|b\|=R$ on a closed parameter interval,
\[
 \|x-\gamma(t)\|^2
 =\|x-c\|^2+R^2-2(x-c)\cdot(a\cos t+b\sin t).
\]
Thus the maximum distance on the arc is attained at an endpoint or at a
stationary point of this elementary trigonometric expression.  All three preserved arcs must satisfy the radius-one constraint.  Replacing this conjunction by an ``at least one arc'' test is not conservative; it accepts exterior points.

For the negative half, the certificate uses the rigorously contained finite union
\begin{equation}\label{eq:RM-negative-witness}
 L_-=
 \{x_4\le0\}\cap
 \bigcup_m\overline B_4\left(m,1-\sqrt{\frac58+\|m\|^2}\right),
\end{equation}
with rational witness centers $m$.  Endpoint inclusion is therefore reduced to exact ball inequalities.  The equal-volume theorem of Section~\ref{sec:RM} transfers every strict lower bound proved for one canonical raised Meissner representative to the other.

\subsection{Raised \texorpdfstring{$U_3$}{U3}}
Each positive-half boundary arc has fixed coefficient vectors $\boldsymbol a,\boldsymbol b$ and an elliptical parametrization of the form
\[
 \gamma(t)=\boldsymbol a\cos t+\boldsymbol b\sin t,
 \qquad 0\le t\le\frac\pi2.
\]
The substitution
\begin{equation}\label{eq:qparam}
 q=\tan(t/2),
 \qquad 0\le q\le1,
\end{equation}
covers the complete arc, with $q=0$ and $q=1$ corresponding to its endpoints.  After clearing denominators, every radius-one constraint becomes an integer quartic inequality
\begin{equation}\label{eq:quartic}
 P(q)\ge0\qquad(0\le q\le1).
\end{equation}
This is an alternative adapter for the common fan of
Appendix~\ref{sec:fan}; it is not the interpolation test used by the
specialized $N_{\mathrm{mesh}}=80$ certificate.
Writing $P$ in the Bernstein basis certifies positivity whenever all Bernstein coefficients are nonnegative.  If this fails on $[0,1]$, exact dyadic de Casteljau subdivision produces two child intervals and the test is repeated.  A fixed depth guard returns failure rather than an uncertified acceptance.  The negative half uses the separately frozen rigorous inner model from the earlier raised-$U_3$ certificate.

\subsection{Body 5}
The boundary description of \cite{MRP} splits the relevant support problem into six spherical patches.  On each patch the radial support maximum is attained among a finite set of at most seven candidates.  In the coefficient chart used for the certificate the volume Jacobian is $1/4$, while the support comparisons lie in $\Q(\sqrt5)$.  Their signs are decided exactly by separating the rational and $\sqrt5$ parts and, only after checking the sign needed for squaring, reducing to integer inequalities.

\subsection{The direct AMO peabody}
The construction in \cite{AMO4} gives a complete boundary assembled from pair, triple, and cap pieces; it does not provide a global membership oracle.  The endpoint certificate therefore starts from a rigorous boundary witness rather than pretending that the boundary parametrization itself is a membership test.

Let $G$ be the barycenter of the regular four-simplex.  By simplex symmetry the Chebyshev center is $G$, and the constant-width relation together with Jung's inequality gives the rational inball
\begin{equation}\label{eq:AMO-inball}
 \overline B(G,1/3)\subset\PAMO.
\end{equation}
The following elementary lemma converts a boundary enclosure into an interior certificate.

\begin{lemma}[Inward shrink]\label{lem:inward-shrink}
Let $\overline B(G,r_0)\subset K$, let $x\in K$, and suppose $\|x-c\|\le\varepsilon$, where $\varepsilon\ge0$ is an enclosure radius.  For $0\le\lambda\le1$,
\begin{equation}\label{eq:shrink-ball}
 \overline B\bigl(G+\lambda(c-G),(1-\lambda)r_0-\lambda\varepsilon\bigr)\subset K
\end{equation}
whenever the displayed radius is nonnegative.  In particular, a rational point $p$ belongs to $K$ if
\begin{equation}\label{eq:shrink-test}
 \|p-[G+\lambda(c-G)]\|+\lambda\varepsilon\le(1-\lambda)r_0.
\end{equation}
\end{lemma}

\begin{proof}
For every $y\in \overline B(G,r_0)$, convexity gives $(1-\lambda)y+\lambda x\in K$.  The image of the inball is $\overline B(G+\lambda(x-G),(1-\lambda)r_0)$.  Replacing the unknown $x$ by its enclosure center $c$ loses at most $\lambda\varepsilon$ in radius, which yields \eqref{eq:shrink-ball}.
\end{proof}

In the centered chart $G=0$ and $r_0=1/3$, the implemented test is
\begin{equation}\label{eq:AMO-test}
 \|p-\lambda c\|+\lambda\varepsilon\le\frac{1-\lambda}{3}.
\end{equation}
The term $\lambda\varepsilon$ is essential.  The spherical-cap branch also requires an exact component check excluding the remote positive component; the finite branch-and-bound audit closes on the component containing the regular-simplex direction.

\section{Boundary integration and the apex remainder for Body 5}
\label{app:body5}
The coordinates used for these kernels are those of \cite{MRP}:
$A_i=e_i/\sqrt2$ and
$E=\varphi(A_1+\cdots+A_4)/2$, with $\varphi=(1+\sqrt5)/2$.
All normals in \eqref{eq:B5-flux} are outward. In this coordinate origin
the apex flux is negative; it must not be replaced by its absolute value.

\subsection{A representative face kernel and the quadrature error}
Put $z_0=-1/\sqrt3$, $z_1=(\varphi-1)/\sqrt3$, and, on $[0,1]^2$,
\[
 z=z_0+(z_1-z_0)x,\quad
 b=\frac{1+\sqrt3z}{\sqrt6\sqrt{1-z^2}},\quad
 q_0=\frac{b}{\sqrt{1-b^2}},\quad q=q_0+(1-q_0)y.
\]
The face contribution used in the validator is $I_f=\int_{[0,1]^2}g_f(x,y)\,dx\,dy$,
where
\[
 g_f(x,y)=
 \frac{2(z_1-z_0)(1-q_0)}{1+q^2}
 \left[J_0-\left(\frac{\sqrt3}{2}+\frac z2\right)J_c\right],
 \quad
 J_0=\frac{5\pi}{12}-\frac{3\sqrt3}{4},\quad
 J_c=\frac{11}{12}-\frac{\sqrt3\pi}{6}.
\]
Integrating in $y$ recovers the angular factor
$\pi/2-2\arcsin b$, which explains this transformation.
In the code, \texttt{f\_face2} (implementing $g_f$), \texttt{f\_apex\_arc},
\texttt{f\_base\_arc} and \texttt{f\_base\_vertex} give
$I_f,I_a,I_b,I_v$, respectively, by integration over unit intervals or
squares. Their grids are $64^2,1024,1024,128^2$.

For a $C^2$ kernel $g$ on a rectangle of area $A$ and half-widths
$h_x,h_y$, a midpoint Taylor enclosure has error at most
\[
 A\left(\frac{h_x^2}{6}\sup|g_{xx}|+
        \frac{h_y^2}{6}\sup|g_{yy}|+
        \frac{h_xh_y}{4}\sup|g_{xy}|\right).
\]
Indeed, the linear terms integrate to zero; integrating the absolute
second-order remainder gives the displayed factors. The one-dimensional
version is $\ell^3\sup|g''|/24$. Interval automatic differentiation bounds
these derivatives over the complete cell, including the parameter maps.

\subsection{An exact moment expansion for the apex}
Let $\Lambda=\{\lambda_i\ge0:\sum_{i=1}^4\lambda_i=1\}$, with measure
$d\lambda_1d\lambda_2d\lambda_3$ after eliminating $\lambda_4$; thus
$\int_{\Lambda}1=1/6$. With $s=\sum_i\lambda_i^2$,
$R=\sqrt{(1+s)/2}$ and $c=(5+\sqrt5)/8$,
\begin{equation}\label{eq:B5-apex-integral}
 I_E=\frac{\sqrt5}{4}\int_{\Lambda}(R^{-4}-cR^{-5})\,d\lambda.
\end{equation}
To see the constants, put $v_i=E-A_i$. Then
$v_i\cdot v_j=(1+\delta_{ij})/2$,
$|\det(v_1,\ldots,v_4)|=\sqrt5/4$ and $E\cdot v_i=c$.
For $w=\sum_i\lambda_i v_i$ the boundary point is $E-w/R$,
its outward normal is $-w/R$, and the spherical Jacobian is
$(\sqrt5/4)R^{-4}$. This gives \eqref{eq:B5-apex-integral}.

Set $a_0=13/8$, $q_*=3/13$ and
\[
 \begin{aligned}
 \mathfrak{m}_j&:=\int_{\Lambda}s^j\,d\lambda
 =\frac{j!}{(2j+3)!}
 \sum_{m_1+\cdots+m_4=j}\prod_{i=1}^4\frac{(2m_i)!}{m_i!},\\
 \mu_k&:=\int_{\Lambda}(s-5/8)^k\,d\lambda
 =\sum_{j=0}^k\binom{k}{j}(-5/8)^{k-j}\mathfrak{m}_j.
\end{aligned}
\]
The sum is over nonnegative integers $m_1,\ldots,m_4$.
These are the exact moments of $s^j$ and $(s-5/8)^k$ by the
Dirichlet monomial formula. Since $1/4\le s\le1$,
$|(s-5/8)/a_0|\le q_*$. Write $(a)_0=1$ and
$(a)_k=a(a+1)\cdots(a+k-1)$ for $k\ge1$. For an integer truncation order $N\ge0$, define
\[
 S_1^{(N)}=\sum_{k=0}^{N}(-1)^k(k+1)\mu_k/a_0^k,\qquad
 S_2^{(N)}=\sum_{k=0}^{N}(-1)^k\frac{(5/2)_k}{k!}\mu_k/a_0^k.
\]
Then \eqref{eq:B5-apex-integral} equals
\[
 \frac{\sqrt5}{4}
 \left[4a_0^{-2}(S_1^{(N)}+\varepsilon_1)
       -c\,2^{5/2}a_0^{-5/2}(S_2^{(N)}+\varepsilon_2)\right],
\]
where, for $\nu=N+1$,
\[
 |\varepsilon_1|\le
 \frac{q_*^\nu((\nu+1)-\nu q_*)}{6(1-q_*)^2},\qquad
 |\varepsilon_2|\le
 \frac{(5/2)_\nu q_*^\nu}{6\nu!\,[1-q_*(\nu+5/2)/(\nu+1)]}.
\]
The first bound sums an arithmetico-geometric tail; for the second,
successive absolute terms have ratio at most
$q_*(\nu+5/2)/(\nu+1)<1$. The production value $N=20$ gives
$|\varepsilon_1|<2.046\cdot10^{-13}$ and
$|\varepsilon_2|<7.393\cdot10^{-13}$.
Combining this bound with the four quadrature enclosures in
\eqref{eq:B5-flux}, using outward arithmetic throughout, gives
\eqref{eq:B5-bounds}.

\section{Certificate index and reproducibility}\label{app:repro}
A replay must check input schemas and hashes, geometric membership,
nonoverlap or convexity, and the final exact or outward-rounded sum.
A floating candidate, a stored success flag, and a matching hash do not
replace these checks. The common fan is reconstructed from its refinement
rule; its final threshold test is the integer comparison
\eqref{eq:integer-threshold}.

\begin{table}[ht]
\centering\small
\caption{Proof dependencies and the status of the accompanying review archive.
Full filenames, hashes, commands and logs are in \texttt{CERTIFICATES.md}.}
\label{tab:certificate-index}
\begin{tabularx}{\textwidth}{@{}lXX@{}}
\toprule
ID & Conclusion and record & Review-archive status\\
\midrule
U4-G & Uniform-grid enclosure \eqref{eq:U4-bound};
Arb grid manifest & Source and exact endpoint records available\\
U4-S & Sharper hybrid enclosure \eqref{eq:U4-current};
adaptive six-decimal record & New production certificate, completed checkpoint and log available; local audit passed\\
RM-L & Inner-polytope bound \eqref{eq:RM-lower};
membership and PL boundary checks & Compact data and exact membership/convexity verifier available\\
R-C & Two raised-body upper bounds and the final
$N_{\mathrm{mesh}}=80$ lower bound \eqref{eq:KU-bounds} & Recovered source/data; complete fresh replay passed\\
B5 & Boundary enclosure \eqref{eq:B5-bounds} & Standalone source and component records available\\
FAN & Common-fan thresholds, including \eqref{eq:AMO-k5} & Code archive, level-5 records and AMO log available\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Distinct certificate versions.}
U4-G uses $60$-digit uniform integration; U4-S uses $50$-digit hybrid
refinement. The older \nolinkurl{raised_u3_certified_simplicial_lower_n80.json}
differs from R-C's rational-ray record in
\nolinkurl{Manitoba_full_comparison_certificates_20260929_v2.zip}:
\texttt{certify\_comparison.py}, \texttt{raised\_comparison\_compact.npz}
and \texttt{rm\_lower.npz} (checker digest prefix \texttt{b3aadabd3843}).
The new U4-S \nolinkurl{u4_6dp_adaptive_certificate.json}, supplied on
October~21, 2026, has digest prefix \texttt{a5b0a863c50d}; its completed
checkpoint has prefix \texttt{5ccfe5a3c878}. The historical JSON with
prefix \texttt{b787db8a5fad} remains unrecovered. The supplement preserves
full hashes and the original returned files.

\paragraph{Scope of the present draft.}
The R-C source and both NPZ inputs match their recorded SHA-256 hashes.
A complete replay on October~16, 2026 reproduced all four exact bounds;
its rational-ray $U_3$ lower bound differs from the older
interval-determinant record. For U4-S, the returned log records a complete
adaptive run of about $83$ minutes. A local audit checks hashes,
checkpoint counters, exact imported endpoints and aggregation; a local
checkpoint replay recomputes the six one-dimensional integrals and total.
Both passed, without repeating the adaptive two-dimensional integration.
Enclosure~\eqref{eq:U4-current} lies inside $(0.2218355,0.2218365)$,
certifying rounding to $0.221836$ at six decimals, but not seven.
The computational audits and replays described above establish the
documented scope of numerical certificate checking and reproduction.
The author's human review and understanding of the manuscript are declared
separately on the first page. In particular, the complete adaptive
two-dimensional production run was not independently repeated.

\paragraph{Code and data availability.}
Code, compact data and certificates are available at
\href{https://github.com/WangHangang/4d-constant-width-certificates}{\nolinkurl{WangHangang/4d-constant-width-certificates}}.
For this revision, use commit
\href{https://github.com/WangHangang/4d-constant-width-certificates/tree/5d69e0be6ea17ea2f8e458543ab5e308b31d0dd9}{\texttt{5d69e0be6ea1}}, directory
\texttt{manuscript1/}. Its \texttt{CERTIFICATES.md} maps the claims to
their inputs and replay scope. The original large raised-Meissner datasets
have a separately linked Zenodo archive. For U4-S, the supplement's
\nolinkurl{docs/U4_S_RETURN_AUDIT.md} gives the provenance, audit scope
and commands for checkpoint replay or a fresh adaptive run.

\section{Exact threshold arithmetic}\label{app:integer}
For a rational common-fan lower bound $L=N/Q$, the separator test is \eqref{eq:integer-threshold}.  For the raised Meissner exact lower bound \eqref{eq:RM-lower}, both sides are positive and
\[
 \frac{S\sqrt2}{192D^4}>\frac{4437}{20000}
\]
is equivalent to
\[
 2(20000S)^2>(4437\cdot192D^4)^2,
\]
where
\[
 S=36415211368949752100591187,
 \qquad D=1048576.
\]
Thus the strict comparison is an integer statement once the inner-polytope containment has been certified.

\enlargethispage{2\baselineskip}

\end{document}